\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\usepackage{pict2e,xcolor}
\definecolor{ink}{RGB}{25,52,83}
\definecolor{accent}{RGB}{0,117,110}
\definecolor{greyline}{RGB}{150,158,168}
\newcommand{\runningtitle}{Wasserstein radii from local transport costs}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Wasserstein Radii from Local Transport Costs},
  pdfkeywords={Wasserstein distance, circumradius, multi-marginal transport, graph flows}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cO}{\mathcal O}
\newcommand{\cF}{\mathcal F}
\newcommand{\cP}{\mathcal P}

\newcommand{\bmu}{\boldsymbol{\mu}}
\newcommand{\bnu}{\boldsymbol{\nu}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\begin{document}
\title{Wasserstein Radii from Local Transport Costs}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
How well can one estimate the minimum enclosing radius of $N$
probability measures from optimal transport costs on at most $k$
labels at a time? We work with the quadratic Wasserstein distance
on the unit cube. For each group and each choice of nonnegative
pair weights, we observe the minimum expected weighted sum of
squared pairwise distances over joint laws. In dimension $d\ge3$ and
for fixed $k\ge2$, the supremum of the ratio of radii consistent with one
record is $\sqrt2$ as $N$ varies. The supremum of the full
radius divided by the largest local radius is $\sqrt{2k/(k-1)}$.
If $3\le d=o(N)$ and $k/N\to\lambda>0$, both worst-case ratios
converge to $\sqrt{2-\lambda}$. We bound the excess of their
squares over $2-k/N$ by $O(\sqrt{(d/N)\log(eN/d)})$ for $k/N$
bounded away from zero. The lower bounds use atomic laws realizing
all simultaneous pairwise cost constraints of a graph flow problem
up to a common scale. In an auxiliary model of normed linear
quotients, the maximum ratio of the corresponding squared values
is exactly $2-k/N$ for every $N$ and $k$.
\end{abstract}


\section{Introduction}

Suppose a single probability measure must approximate any one of
$N$ possible laws. The smallest worst-case error is the radius
of a minimum enclosing ball. If we have access only to small groups
of the input laws, we can compute each local radius. Even if we know
all weighted joint transport costs on each group, we may still be
unable to determine the radius of the full family.

Consider the four-label example in Section~\ref{sec:square}.
One family consists of four point masses at the corners of a small
square. Each law in the other family puts mass on the same 24 sites
along the boundary of the unit square. All six pairwise distances
agree between the families. On any triple, one joint law realizes
all three pairwise minima in each family, so every nonnegatively
weighted optimum on that triple agrees as well. Yet the full
squared radii are in the ratio $5/4$.

\lead{The observation}
Write $Q_d=[0,1]^d$ and let $Z_d=\cP(Q_d)$ be the space of Borel probability measures on $Q_d$ with the quadratic
Wasserstein distance $W_2$. Thus $W_2^2(\mu,\nu)$ is the minimum
of $\E|X-Y|^2$ over couplings of the two laws.
Write $[N]=\{1,\ldots,N\}$. For $\bmu=(\mu_i)_{i=1}^N$ put
\[
 r(\bmu)=\min_{\eta\in Z_d}\max_i W_2(\mu_i,\eta),\qquad
 r_k(\bmu)=\max_{\varnothing\ne S\subseteq[N],\ |S|\le k}
                         r((\mu_i)_{i\in S}).
\]
Centers range over all laws on the cube. For $w=(w_{ij})_{i<j}\ge0$
define
\begin{equation}\label{eq:J}
 \cJ_{\bmu}(w)=\min_{X_i\sim\mu_i}
                    \E\sum_{i<j} w_{ij}|X_i-X_j|^2 .
\end{equation}
One joint law must serve all the pairs. The record $\cO_k$ consists
of these values whenever the positive edges use at most $k$ labels.
Weights are arbitrary nonnegative reals. We retain the labels and
weights, and observe only the optimal values. Unused coordinates can
be adjoined independently. In particular, single-edge queries give
$D_{ij}=W_2^2(\mu_i,\mu_j)$.

For $2\le k\le N$, define the two squared ratios
\begin{equation}\label{eq:AB}
 A_{N,k,d}=\sup_{\cO_k(\bmu)=\cO_k(\bnu)}
               \frac{r(\bmu)^2}{r(\bnu)^2},\qquad
 B_{N,k,d}=\sup_{\bmu}\frac{r(\bmu)^2}{r_k(\bmu)^2}.
\end{equation}
We take the suprema over positive denominators. Different labels may carry
the same law. The first quantity measures ambiguity given an entire record.
The second measures the loss from using the largest local radius
directly. We shall see that the record determines $r_k$, so $A\le B$.

\begin{theorem}[Sharp local bounds]\label{thm:main}
For each $d\ge3$ and $k\ge2$,
\[
 \sup_{N\ge k} A_{N,k,d}=2,\qquad
 \sup_{N\ge k} B_{N,k,d}=\frac{2k}{k-1}.
\]
More precisely, for $d\ge3$ and $C_{N,k}=k(N-1)/(N(k-1))$,
\begin{equation}\label{eq:finite}
 2-\frac{k}{N}\le A_{N,k,d}\le2,\qquad
 C_{N,k}\left(2-\frac{k}{N}\right)\le B_{N,k,d}\le 2C_{N,k}.
\end{equation}
Both upper bounds hold in every dimension. For $k<N$, a single
sequence of pairs of equidistant, finitely supported families gives
both lower bounds. The two records agree exactly at every step.
\end{theorem}

\begin{theorem}[A positive fraction of the labels]\label{thm:prop}
Fix $0<\lambda_0\le1$. If $k/N\ge\lambda_0$ and $1\le d\le N$, then
\begin{equation}\label{eq:quant}
 B_{N,k,d}\le 2-\frac{k}{N}
     +O_{\lambda_0}\!\left(
          \sqrt{\frac dN\log\frac{eN}{d}}\right).
\end{equation}
Consequently, if $3\le d=o(N)$ and $k/N\to\lambda\in(0,1]$,
\[
               A_{N,k,d},\ B_{N,k,d}\ \longrightarrow\ 2-\lambda .
\]
\end{theorem}

In particular, observing half of the labels at a time in dimension
three leaves a limiting radius ratio of $\sqrt{3/2}$. If $k\to\infty$ with $k=o(N)$, both squared ratios tend to $2$ by
\eqref{eq:finite}. The families in these assertions may change with
$N$. For any one family the local radii increase to the full radius,
even for infinitely many inputs (Section~\ref{sec:upper}).

\subsection*{Relation to earlier work}

Wang, Li, Yang and Ding \cite[eq.~(2)]{wang} formulate the
Wasserstein ball center problem and develop an algorithm for
discrete inputs with fixed center support. We study the value
of the minimax problem when only local optimal costs are given.
The center may have arbitrary support in $Q_d$. Our bounds
concern information, with no restriction on computation.

The Euclidean radius factor $\sqrt{C_{N,k}}$ comes from Henk's
generalized Jung inequality \cite[Theorem~1]{henk}, in the
finite-set formulation of Kerber and Sharathkumar
\cite[Theorem~24]{kerber}. Section~\ref{sec:upper} explains why
it applies on the support of an optimal weight vector even if the
full array of pairwise distances has no Euclidean realization.

Agueh and Carlier \cite[Section~4]{ac} relate Wasserstein barycenters
to multi-marginal transport. Pass \cite[Theorem~5]{pass} relates
maximum variance to the circumradius of a Dirac embedding. Here
the inputs themselves are laws. For any randomized center, the
ordinary mixture of its possible values has squared loss against
each input at most the expected squared loss, by convexity.
The pairwise lower bound and the random choice of an input as
center occur in von Lindheim \cite[Propositions~4.2 and~4.3]{lindheim}
for discrete laws. Section~\ref{sec:upper} gives the needed arguments
for arbitrary laws, including those with nonunique optimal couplings.

Panaretos and Zemel \cite[Section~2.3]{pz} treat compatibility of
optimal maps. Li and Anantharam \cite{la} study simultaneous control
of pair costs by a common coupling. In our problem small groups
may optimize independently. The common mass and subdivision in
Section~\ref{sec:flow} draw on the near-isometric snowflake embedding
of Andoni, Naor and Neiman \cite[Theorem~1]{ann}. For a restricted
class of drawn networks we preserve a whole region of simultaneous
cost bounds exactly. Approximate agreement of pairwise distances
would not suffice for equality of the observations.

\lead{Plan of proof}
Section~\ref{sec:upper} proves the upper bounds in
Theorem~\ref{thm:main}. Sections~\ref{sec:flow}--\ref{sec:sharp}
construct the examples and prove the sharp finite comparison for
normed quotients. The finite quotient formula generally fails for
Wasserstein families, as the planar example in Section~\ref{sec:end}
shows. Section~\ref{sec:rate} proves
Theorem~\ref{thm:prop} by coupling locally sampled laws while
preserving each marginal. Section~\ref{sec:end} gives the optimal
multiplicative estimation guarantees.

\section{What the local data determine}\label{sec:upper}

Let $\Delta_N$ be the probability simplex on $[N]$. For $p\in\Delta_N$ write
\[
 V(p)=\min_{\eta\in Z_d}\sum_i p_i W_2^2(\mu_i,\eta),\qquad
 P(p)=\sum_{i<j}p_i p_jD_{ij},\qquad P_*=\max_{p\in\Delta_N}P(p).
\]
We say that a group is \emph{compatible} if one joint law attains
all its pairwise minima. This can be read from a single query with
all weights positive on the group once the pair values are known.

\begin{lemma}[Variance and radius]\label{lem:var}
For every finite family,
\begin{equation}\label{eq:var}
 V(p)=\cJ_{\bmu}((p_ip_j)_{i<j}),\qquad
 r^2=\max_p V(p),\qquad r_k^2=\max_{|\supp p|\le k}V(p).
\end{equation}
We have $P(p)\le V(p)\le2P(p)$. The first inequality is an equality
exactly when the labels of positive weight are compatible.
\end{lemma}
\begin{proof}
On the compact cube the space of laws is compact in the weak
topology, which is metrized here by $W_2$.
Marginal constraints are closed and the costs are continuous.
For a joint sample put $\bar X=\sum_i p_i X_i$. Then
\begin{equation}\label{eq:anova}
 \sum_i p_i|X_i-z|^2
 =\sum_{i<j}p_ip_j|X_i-X_j|^2+|\bar X-z|^2 .
\end{equation}
The law of $\bar X$ is an admissible center. Conversely, given a
center, glue optimal couplings to it by sampling the inputs
conditionally independently given the center variable. Applying
\eqref{eq:anova} in both directions gives the first identity.

The set of vectors $(W_2^2(\mu_i,\eta))_i$ plus the nonnegative
orthant is closed, by compactness. It is convex because one can mix
couplings to different centers. If $t<r^2$, strictly separate
$t\mathbf 1$ from this set. A separating functional bounded below on
the set has nonnegative coefficients, which we normalize to sum to
one. This gives $V(p)>t$. The reverse bound follows by averaging,
and continuity gives attainment. Apply this argument on every
subfamily to obtain the third identity.

Separate minimization of the pair costs gives $P\le V$, with the
stated equality criterion by attainment. Taking the center $\mu_j$
and averaging the resulting costs over $j$ with weights $p_j$ gives
$V\le2P$.
\end{proof}

The full function $\cJ$ also decides whether proposed upper bounds
$t_{ij}$ on $\E|X_i-X_j|^2$ can be met simultaneously. Indeed,
the achievable cost vectors plus the nonnegative orthant form a
closed convex set. The same separation argument gives the test
$\sum w_{ij}t_{ij}\ge\cJ(w)$ for all $w\ge0$.

\begin{proposition}[Finite size and scale]\label{prop:strict}
With $C_{N,k}$ as in Theorem~\ref{thm:main},
\begin{equation}\label{eq:strict}
 \frac{P_*}{C_{N,k}}\le r_k^2,\qquad
 P_*\le r^2\le 2P_*-\frac{4P_*^2}{d}.
\end{equation}
If the whole family is compatible, then $r^2=P_*$ and
$r^2\le C_{N,k}r_k^2$.
\end{proposition}
\begin{proof}
Let $P_m$ be the maximum of $P$ on supports of size at most $m$. If a
maximizer has $m$ positive entries, then
$\sum_j p_jD_{ij}=2P_m$ throughout its support, by stationarity
on that face and averaging. Delete a smallest mass $s\le1/m$ and
renormalize. For $m>k$ this gives
\[
 P_{m-1}\ge\frac{1-2s}{(1-s)^2}P_m
           \ge\frac{m(m-2)}{(m-1)^2}P_m.
\]
If the support was smaller, $P_{m-1}=P_m$ and the same bound holds. Multiplication from $m=k+1$ to $N$ gives the first bound,
since $r_k^2\ge P_k$.

For the second, let $c$ be the cube center. In an optimal pair
coupling replace the second variable by $(1-t)X_j+tc$,
$0\le t\le1$. For fixed $j$ its law is the same center for all $i$.
Expanding the square and averaging with weights $p_i p_j$ gives
\[
 V(p)\le 2(1-t)P(p)+t^2\sum_i p_i\E|X_i-c|^2
       \le 2(1-t)P_*+t^2d/4 .
\]
Since $P_*\le r^2\le d/4$ by the point mass at $c$, take
$t=4P_*/d$. The compatibility claim follows from Lemma~\ref{lem:var}.
\end{proof}

\lead{Connection with the Euclidean result}
The deletion argument gives a direct proof of the first bound.
Alternatively, on the support $I$ of a maximizer of $P$, every
zero-sum direction $z$ permits small perturbations of both signs.
The second derivative gives $z^\top D_I z\le0$. Thus $D_I$ is
a squared Euclidean distance matrix by Schoenberg's criterion
\cite{sch}. Indeed, with $H$ the orthogonal projection onto the
zero-sum subspace, $-HD_I H/2$ is a Gram matrix realizing these
squared distances, as one sees by testing $e_i-e_j$.
The variance identity and minimax argument of Lemma~\ref{lem:var},
applied to Dirac masses at these Euclidean points, give $P_*$
as their squared radius. One may first translate and scale the points
into a cube. For $|I|>k$, Henk's inequality then gives
$P_*\le C_{|I|,k} P_k\le C_{N,k}P_k$. For $|I|\le k$ the bound
is immediate.

\lead{Consequences for observation}
Thus two families with the same record have the same $P_*$ and
$r_k$, proving the upper bounds of \eqref{eq:finite}.
A nonconstant family has $P_*>0$, so equality in the upper bound
$2$ for the squared ambiguity is impossible for an individual pair.
For an arbitrary nonempty collection of laws, use suprema over
finite subfamilies in the definition of $r_k$. By compactness, the
full radius is the supremum of all finite radii, since the
corresponding closed balls have the finite intersection property.
Consequently $r_k\uparrow r$ and $r^2\le 2k r_k^2/(k-1)$.
This pointwise convergence is consistent with the worst-case
bounds of Theorem~\ref{thm:main}.

\lead{A restriction on the examples}
Suppose one reference law has a unique optimal coupling to each
other law, induced by a map from the reference. If all triples
containing the reference are compatible, use all those maps on
the same reference variable. Each pair then has its optimal law
of transport as witnessed by the corresponding triple. Thus the
whole family is compatible. This explains why the freedom to
choose different couplings matters for the lower bounds.

\begin{corollary}[One-dimensional ground space]\label{cor:line}
For every $2\le k\le N$, $A_{N,k,1}=1$ and $B_{N,k,1}=C_{N,k}$.
\end{corollary}
\begin{proof}
Applying all quantile functions to the same uniform variable makes
every pair optimal \cite[Proposition~5]{la}. Hence $r^2=P_*$ and
the upper bounds follow. To attain the second, choose
$0<\epsilon<1/(N+1)$ and let law $i$ put mass $1/N$ at each of
the $N$ locations
\[
           j/(N+1)+\epsilon\ind_{\{j=i\}},\qquad 1\le j\le N.
\]
The order is unchanged, so all distinct pairs have squared distance
$2\epsilon^2/N$. On $s$ labels the uniform vector maximizes
$P(p)=(\epsilon^2/N)(1-\sum_i p_i^2)$, giving the claimed ratio.
\end{proof}

\section{Realizing simultaneous flow costs by atomic laws}\label{sec:flow}

Orient the edges of a finite connected simple graph $G=(V,E)$
arbitrarily and give them lengths $\ell_e>0$. Flows are real and
signed. Write $\dv f$ for outgoing minus incoming flow and
$\norm f_\ell=\sum_e\ell_e|f(e)|$. For each label prescribe a
vector $b_i\in\R^V$ with coordinate sum zero. Consider the function
\begin{equation}\label{eq:flow}
 \cF_b(w)=\min_{\dv f_i=b_i}\sum_{i<j}w_{ij}\norm{f_i-f_j}_\ell .
\end{equation}
Each label uses the same flow in all its comparisons. Adding the
same zero-sum vector to the divergences does not affect the costs.
For $b_i=\delta_{v_i}-\delta_o$ the separate pair minimum is the
shortest-path distance between terminals $v_i,v_j$. A path attains
it, and testing divergence against distance to $v_j$ proves the
lower bound. If some terminals lie in a subtree preserving their
distances, routing them to the same point of that tree attains
all these minima. Append a common path to $o$ if needed.

\begin{theorem}[Simultaneous realization]\label{thm:real}
Suppose $G$ has a polygonal embedding in $\R^d$ in which the
outgoing straight segments at each vertex or bend meet at angles
of at least $\pi/2$. Their Euclidean lengths need not agree with
$\ell_e$. There exist finite atomic laws $\mu_i$ on $Q_d$ and
$\gamma>0$ such that for every array $t=(t_{ij})_{i<j}$,
\begin{align*}
 &\exists\ (X_i\sim\mu_i)_i\text{ jointly with }
              \E|X_i-X_j|^2\le\gamma t_{ij}\text{ for all }i<j\\
 &\qquad\Longleftrightarrow\
   \exists\ (f_i)_i\text{ with }\dv f_i=b_i,\quad
                         \norm{f_i-f_j}_\ell\le t_{ij}\text{ for all }i<j .
\end{align*}
In particular $\cJ_{\bmu}(w)=\gamma\cF_b(w)$ for every $w\ge0$.
Rational divergences allow equal-mass empirical laws with repeated
points. Any finite list of realizations can use a common $\gamma$.
\end{theorem}

Every graph of maximum degree three admits the required drawing
in $\R^3$. Place vertex $j$ at $(10j,0,0)$ and give it exits with
relative positions $(-1,0,0),(1,0,0),(0,1,0)$. Assign distinct
positive heights to the edges. Raise each edge's two exits to its
height, run them to $y=3$, and join along the $x$ direction.
The exits have distinct $x$ coordinates, so the vertical segments
miss the other routes. Only the prescribed endpoints meet.

\begin{proof}
We may assume there is at least one edge. Otherwise all the laws
can be a common point mass. We first choose the drawing at a fine
scale, then choose a common background mass. Both choices are
independent of the queried bounds.

\lead{Subdivision and routing}
Give the straight segments of edge $e$ positive shares of $\ell_e$
summing to $\ell_e$. For a segment of geometric length $a$ with
share $l$, choose $q=\lceil a^2/(hl)\rceil\ge2$ for a small
common $h>0$. There are $q$ positive steps of total length $a$
and total squared length $hl$. Equal steps give $a^2/q\le hl$.
Let one step decrease to zero, keeping the others equal. The
limiting sum $a^2/(q-1)$ exceeds $hl$, so continuity suffices.
Assign each short edge its squared step length as cost. Write
$G_h$ for this subdivision, $V_h$ for its vertices and
$\norm{\cdot}_h$ for its flow norm. Orient it consistently.

For each tuple $x_1,\ldots,x_N$ of subdivision vertices we can
route unit flows $P_i$ from $x_i$ to a fixed vertex $o$ such that
\begin{equation}\label{eq:routing}
                 \norm{P_i-P_j}_h\le |x_i-x_j|^2
                       \qquad(i<j).
\end{equation}
Indeed, on a single segment or a small star the cost of the tree
path between two vertices is at most their squared distance. On
one arm use $\sum a_j^2\le(\sum a_j)^2$ for positive steps.
On different arms use also the angle condition.
Choose a Lebesgue number $\rho>0$ for an open cover of the compact
drawing by such neighborhoods, before subdivision. Connect two
entries of the tuple if their distance is less than $\rho/(2N)$.
Every component has diameter below $\rho$. Route each entry to
one chosen entry in its component along the local tree, then use
the same simple path from this entry to $o$. Common suffixes cancel.
Between components the cost is at most $4h\sum_e\ell_e$, since
each route has at most two simple pieces. Choosing this bound
below $(\rho/(2N))^2$ proves \eqref{eq:routing}. We count signed
net traversals even if the two pieces overlap.

\lead{From couplings to flows}
Extend the $b_i$ by zero to new vertices. At $x\in V_h$ put
unnormalized mass $B+b_i(x)$ in law $i$, where the integer $B$
will be sufficiently large. The common total is $M=B|V_h|$.
For a joint law of the normalized measures, apply \eqref{eq:routing}
to every tuple and put $F_i=M\E P_i$. We have
\[
 \dv F_i=B\mathbf1+b_i-M\delta_o,\qquad
 \norm{F_i-F_j}_h\le M\E|X_i-X_j|^2 .
\]
Subtract a common flow of divergence $B\mathbf1-M\delta_o$.
The remaining flows are constant on the steps of each original
edge because the internal divergence is zero. They yield flows
$f_i$ on $G$ with
\begin{equation}\label{eq:lowerflow}
 \dv f_i=b_i,\qquad h\norm{f_i-f_j}_\ell\le M\E|X_i-X_j|^2 .
\end{equation}

\lead{A finite list suffices for all budgets}
Fix $f_1$ at any feasible value by subtracting a common circulation.
Consider the polyhedron in $f_i,u_{ije}$ given by this constraint,
the divergences and
\[
            u_{ije}\ge\pm(f_i(e)-f_j(e)) \quad(i<j,\ e\in E).
\]
It has no line. Both signs would force the direction of every $u$
and every flow difference to vanish, and $f_1$ is fixed.
Every feasible point is a convex combination of vertices plus a
recession vector. To see this, at a nonvertex move in both directions
along a line preserving the active equalities. Two finite endpoints
give a convex combination. With one infinite end, the point is a
finite endpoint plus a recession direction. Each finite endpoint
adds an independent active constraint, so induction terminates.
There are only finitely many vertices, since each is determined by
a choice of active constraints. All recession coordinates in $u$ are
nonnegative. At each vertex $u_{ije}=|f_i(e)-f_j(e)|$, since
any slack in this absolute-value bound permits perturbation both
ways. Thus each feasible cost vector dominates a convex combination
of vertex cost vectors. This also gives attainment in \eqref{eq:flow}.

\lead{From flows to couplings}
Choose an integer $U$ bounding the absolute flow entries at all
these vertices. Copy the flows of one vertex onto all the steps
of the respective edges. On a step $x\to y$ with values $a_i$,
use Lebesgue mass $dt$ on $[-U,U]$. Put coordinate $i$ at $x$
when $t<a_i$ and at $y$ otherwise. Marginal $i$ receives $U+a_i$
at $x$ and $U-a_i$ at $y$. The mass separating $i$ and $j$ is
exactly $|a_i-a_j|$. Summing over steps gives marginal
$U\deg_{G_h}(z)+b_i(z)$ at $z$. Choose $B$ larger than every
$U\deg_{G_h}(z)$ and $|b_i(z)|$, and add mass $B-U\deg_{G_h}(z)$
on the constant tuple at $z$. Normalization gives precisely the
prescribed laws and pair costs $h\norm{f_i-f_j}_\ell/M$.
Mixing these couplings realizes any convex combination in the
preceding paragraph. Together with \eqref{eq:lowerflow} this proves
both implications.

Finally apply a similarity of ratio $s>0$ taking the drawing into
the cube. Then $\gamma=s^2h/M$. Shrinking further synchronizes the
scales of finitely many examples. For rational divergences the
marginal masses are rational, so a common denominator suffices for
the empirical representation.
\end{proof}

The theorem concerns the set of feasible \emph{upper bounds}.
Actual cost vectors of arbitrary couplings may be much larger
than the vectors needed for this set. In particular, no assertion
about a bijection between optimizers is required.

\Needspace{25\baselineskip}
\section{A four-label example in the plane}\label{sec:square}

The next example fixes all masses and locations. It also shows why
checking every triple may miss the cost of making four choices agree.

\begin{proposition}\label{prop:square}
Let $x_0,\ldots,x_{23}$ run counterclockwise around the unit square
in steps of $1/6$, starting at $(0,0)$, with $v_i=x_{6i}$ for
$i=0,1,2,3$. Put $\gamma=1/432$ and
\[
 \mu_i=\frac{3\sum_{j=0}^{23}\delta_{x_j}+\delta_{v_i}-\delta_{v_0}}{72},
 \qquad \nu_i=\delta_{\sqrt\gamma\,v_i}.
\]
Then $\cO_3(\bmu)=\cO_3(\bnu)$, whereas
$r(\bmu)^2=5\gamma/8$ and $r(\bnu)^2=\gamma/2$.
\end{proposition}

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(350,101)
\color{ink}
\linethickness{.65pt}
\polyline(24,13)(96,13)(96,85)(24,85)(24,13)
\multiput(24,13)(12,0){7}{\circle*{3}}
\multiput(24,85)(12,0){7}{\circle*{3}}
\multiput(24,25)(0,12){5}{\circle*{3}}
\multiput(96,25)(0,12){5}{\circle*{3}}
\put(14,7){\makebox(0,0){$v_0$}}
\put(106,7){\makebox(0,0){$v_1$}}
\put(106,91){\makebox(0,0){$v_2$}}
\put(14,91){\makebox(0,0){$v_3$}}
\put(60,49){\makebox(0,0){$\mu_2$}}
\color{accent}\put(24,13){\circle{9}}\put(96,85){\circle{9}}
\put(38,26){\makebox(0,0){\small $-1$}}
\put(81,72){\makebox(0,0){\small $+1$}}
\color{greyline}\linethickness{.7pt}
\polyline(148,13)(220,13)(220,85)(148,85)(148,13)
\polyline(272,13)(344,13)(344,85)(272,85)(272,13)
\color{accent}\linethickness{1.8pt}
\polyline(148,13)(220,13)(220,85)
\polyline(272,13)(344,13)(344,85)(272,85)
\color{ink}
\multiput(148,13)(72,0){2}{\circle*{5}}
\put(220,85){\circle*{5}}\put(148,85){\circle{5}}
\multiput(272,13)(72,0){2}{\circle*{5}}
\multiput(272,85)(72,0){2}{\circle*{5}}
\put(184,49){\makebox(0,0){\small Three labels}}
\put(308,49){\makebox(0,0){\small Four labels}}
\end{picture}
\par\smallskip
\parbox{.94\linewidth}{\small\textbf{Figure 1.}
Left, the changes from three units per site before normalization.
Middle, a two-edge path realizes all distances on a triple.
Right, deleting the left edge gives one pair a detour of two units.}
\end{center}

\begin{proof}
Use the cycle of four unit edges. The subdivision above gives
$h=1/6$, $B=3$, $M=72$ in Section~\ref{sec:flow}. We verify
\eqref{eq:routing} directly. Among at most four occupied sites
omit a longest empty gap between consecutive occupied sites,
of length at least six steps. On the remaining path of at most 18 steps,
route to one occupied site and append a common route to $v_0$,
which cancels in differences. A single site needs only the common
route.
Measure coordinates in step units. If the path between two sites
uses the same side or the two arms of an adjacent corner, the
desired bound follows as in Section~\ref{sec:flow}. If that direct
route was cut, it contained the omitted gap, so its length was at
least six. Its squared chord is at least $6^2/2=18$. Opposite
sides give at least $36$. This proves the bound in every case.

For the reverse construction on any spanning path, route each
terminal to $v_0$ within that path. The threshold construction works
with $U=1$ since the flows are $0,\pm1$ and the degrees are two.
Thus each such path yields a joint law with costs equal to $\gamma$
times its path distances. Every triple is contained in a two-edge
path preserving the three cycle distances. These distances, times
$\gamma$, are precisely the squared distances of the four point
masses. The lower bound \eqref{eq:lowerflow} gives equality of
all the asserted local costs.

For a lower bound on the global cost, orient the four edges around
the cycle starting at $v_0$. The flow for label $i$ has value
$z_i-1$ on the first $i$ edges and $z_i$ on the rest. For $i<j$
its distance to flow $j$ is
\[
 (j-i)|1+z_i-z_j|+(4-j+i)|z_i-z_j|.
\]
Each opposite pair costs at least two. The four adjacent pairs
cost in total at least
\[
 4+2\bigl(|z_0-z_1|+|z_1-z_2|+|z_2-z_3|+|1+z_0-z_3|\bigr)\ge6.
\]
Uniform weights therefore give $V\ge10\gamma/16$. Conversely,
average the four laws obtained by deleting a single edge.
Their mean cost in units of $\gamma$ is $3/2$ on adjacent pairs
and $2$ on opposite pairs. For any $p$ this gives
\[
 \frac{V(p)}{\gamma}
 \le\frac34\left(1-\sum_i p_i^2\right)+\frac12(p_0p_2+p_1p_3)
 \le\frac34-\frac12\sum_i p_i^2\le\frac58 .
\]
The point masses have radius $\sqrt{\gamma/2}$ by the square
center and an opposite pair. This completes the comparison.
\end{proof}

\section{An exact finite comparison and the sharp examples}\label{sec:sharp}

There is a useful finite problem between the variance bound and
its geometric realization. Let $X$ be any real normed space, $K$
a closed linear subspace, and $b_1,\ldots,b_N$ cosets of $K$.
Define
\[
 J(w)=\inf_{f_i\in b_i}\sum_{i<j}w_{ij}\norm{f_i-f_j},\quad
 V(p)=J((p_i p_j)_{i<j}),\quad R^2=\sup_{p\in\Delta_N} V(p).
\]
This is a variational definition of $R$. We make no identification
with the enclosing radius in the quotient norm. It includes
\eqref{eq:flow} by taking $K$ to be the space of circulations.
The cost uses the norm to the first power, as in \eqref{eq:flow}.

\subsection{Comparison by averaging representatives}

\begin{theorem}[Finite quotient comparison]\label{thm:quot}
Among pairs of such systems with identical $J$ on all groups of at most
$k$ labels, the largest possible ratio $R_+^2/R_-^2$ with $R_->0$
is $2-k/N$. The same maximum holds if only the values of $V$ on
weights supported on at most $k$ labels are required to agree.

More generally, let the plus system be a normed quotient as above
and the minus system be either a normed quotient or a Wasserstein
family. Use $R_-=r$ in the latter case. For $N\ge3$, put
\[
 a=2-k/N,\qquad c=(N-k)/(N-2),\qquad
 \beta=c\left(1+\frac{1-c}{a}\right).
\]
If $V_+(p)\le L V_-(p)$ for all
$p$ with $|\supp p|\le k$, where $L\ge0$, then for every $p$,
\begin{equation}\label{eq:stab}
 V_+(p)\le L\left(a-\beta\sum_i(p_i-1/N)^2\right)R_-^2 .
\end{equation}
\end{theorem}

In particular, when $k<N$, equality in the ratio bound with $L=1$
requires the uniform vector to maximize the numerator. Indeed,
$V_+$ is upper semicontinuous as an infimum of continuous functions,
so a maximum exists, and \eqref{eq:stab} excludes every nonuniform
maximizer at equality. The main point is that the bound holds for
the whole class of normed quotients. We need no inner product on $X$.

\begin{proof}[Proof of the upper bound]
The case $k=N$ follows directly, and includes $N=2$.
Fix $p$ and write $s_S=\sum_{i\in S}p_i$ for every $k$-set $S$.
Use $p^S$ for its normalized restriction when $s_S>0$.
Terms multiplied by $s_S^2$ are zero when $s_S=0$.
Let $m=\binom{N-2}{k-2}$. Choose representatives $f_i^S\in b_i$
in the plus system for $i\in S$. Form
\[
 g_i^S=\begin{cases}
       \sum_{h\in S}p_h(f_i^S-f_h^S),&i\in S,\\
       0,&i\notin S,
       \end{cases}
 \qquad F_i=m^{-1}\sum_{|S|=k} g_i^S .
\]
Modulo $K$, $F_i$ equals $b_i-\sum_h p_h b_h$, since each pair
occurs $m$ times. A common translation restores the prescribed
cosets. For fixed $S$, pairs inside $S$ contribute $s_S$ times
the local unnormalized cost to $\sum_{i<j}p_i p_j\norm{g_i^S-g_j^S}$.
Pairs with one endpoint outside contribute at most $2(1-s_S)$
times that cost by the triangle inequality. Summing and taking the
local infima yields
\begin{equation}\label{eq:subsets}
 V_+(p)\le \frac1m\sum_{|S|=k}(2-s_S)s_S^2 V_+(p^S).
\end{equation}
This step uses linear combinations of representatives. Arbitrary
Wasserstein input laws do not come with this operation on lifts.

Replace $V_+$ in the sum by $L V_-$. For any one feasible global
choice in the minus system, let $D'_{ij}$ denote its pair costs.
In the measure case this means $\E|X_i-X_j|^2$ under one coupling.
Restriction gives $s_S^2 V_-(p^S)\le
\sum_{i<j,\ i,j\in S}p_i p_jD'_{ij}$. Among $k$-sets containing
$i,j$, each other label occurs in a fraction $(k-2)/(N-2)=1-c$
of the sets. Thus the average of $2-s_S$ is $1+c-c(p_i+p_j)$.
Hence
\begin{equation}\label{eq:coeff}
 V_+(p)\le L\sum_{i<j}p_ip_j[1+c-c(p_i+p_j)]D'_{ij}.
\end{equation}

We now dominate the coefficients by a single product. Put
$u=1/N$, $t=c/a$, $\sigma=\sum_i(p_i-u)^2$ and
\[
            x_i=t(p_i-u),\qquad
            q_i=p_i\sqrt{(1-x_i)^2+x_i^2}.
\]
Since $a=1+c-2cu$, Cauchy--Schwarz on the two vectors
$(1-x_i,x_i)$ and $(1-x_j,-x_j)$ gives
\[
 p_ip_j[1+c-c(p_i+p_j)]=a p_ip_j(1-x_i-x_j)\le a q_iq_j .
\]
Also $(p_i-u)^2\le(1-u)\sigma$, by taking the inner product of
$p-u\mathbf1$ with $e_i-u\mathbf1$. Since
$\sum_i p_i(p_i-u)=\sigma$, a second use of Cauchy--Schwarz gives
\begin{align*}
 0<\left(\sum_i q_i\right)^2
 &\le \sum_i p_i\big((1-x_i)^2+x_i^2\big)\\
 &\le 1-2t\big(1-t(1-u)\big)\sigma
  =1-(\beta/a)\sigma .
\end{align*}
Take the infimum in \eqref{eq:coeff} after the product bound,
using normalized weights $q/\sum q_i$ in the minus system.
This proves \eqref{eq:stab}.
\end{proof}

\subsection{A graph attaining the finite bound}\label{sec:inc}

Suppose $2\le k<N$. In the incidence graph $G_{N,k}$ join each
terminal $j\in[N]$ to each $k$-set $S$ containing it by a directed
unit edge $j\to S$. Use divergences $b_i=\delta_i-\delta_o$ at a
common root $o$. All terminal distances are two. Any group of
at most $k$ terminals lies in one star realizing these distances.
As a comparison graph take a single unit star with all $N$ leaves.
The two functions in \eqref{eq:flow} agree on every such group,
for all nonnegative weights. The star has $R_-^2=1-1/N$.

\begin{lemma}\label{lem:cert}
For $G_{N,k}$, the value at uniform probabilities is
$(1-1/N)(2-k/N)$, equal to $R_+^2$.
\end{lemma}
\begin{proof}
The upper bound follows from \eqref{eq:stab}. For a lower certificate assign label $i$ potentials
at terminals and set vertices by
\[
 u_i(j)=a(N\ind_{\{i=j\}}-1),\qquad
 u_i(S)=(1-1/N)(N\ind_{\{i\in S\}}-k).
\]
At every vertex these sum to zero over $i$. On edge $j\to S$,
order the labels in three blocks, highest first,
\[
                 \{j\}\ \succ\ S^{\mathrm c}\ \succ\ S\setminus\{j\}.
\]
The difference $u_i(j)-u_i(S)$ equals the number of labels
strictly below $i$ minus the number strictly above. The three
values are $N-1$, $k-2$ and $-(N-k+1)$, respectively. Hence for
any numbers $z_i$,
\[
 \sum_i (u_i(j)-u_i(S))z_i
        =\sum_{i\succ h}(z_i-z_h)\le \sum_{i<h}|z_i-z_h| .
\]
Use $z_i=f_i(j\to S)$ and sum over edges. The left side becomes
$\sum_i(u_i(i)-u_i(o))=Na(N-1)$ by divergence. Divide by $N^2$.
\end{proof}

This proves attainment in Theorem~\ref{thm:quot} for $k<N$.
For $k=N$ use two identical nonconstant systems.

\subsection{Matching records exactly in three dimensions}

The incidence graph may have large degrees. Simply perturbing
its distances could distinguish the two records. We now replace
both graphs so that surviving perturbations agree pair by pair.

Choose perfect binary trees $U,T$ with all leaves at depths $p,q$,
respectively, where
$2^p\ge\binom{N-1}{k-1}$ and $q=\lceil\log_2 N\rceil$.
Assign distinct leaves of $T$ to all $N$ labels. Give all tree
edges length $\varepsilon>0$, with $(p+q)\varepsilon<1$.

\begin{itemize}[leftmargin=1.6em]
\item In $G^+$ replace each terminal by the root of a copy $U_i$,
assigning one exit leaf to each incident set. Replace each set
vertex by a copy $T_S$ of $T$. For $i\in S$ join the exit of
$U_i$ for $S$ to the leaf for $i$ in $T_S$ by an edge of length one.
\item In $G^-$ take one copy of $T$. Attach terminal $i$ to its
assigned leaf by an edge of length $1+p\varepsilon$.
\end{itemize}

Both graphs have maximum degree three. If $d_T$ counts edges, the
distance in both graphs between distinct terminals is exactly
\begin{equation}\label{eq:tree}
                D^0_{ij}=2+2p\varepsilon+\varepsilon d_T(i,j).
\end{equation}
In $G^+$ a path using two long edges must pass through a single
$T_S$ and pays at least the displayed amount. Such a path exists.
Any alternative with more long edges uses at least four, costing
more. On each group of at most $k$ terminals the paths via any
one $k$-set $S$ containing that group lie in a distance-preserving
subtree. Thus
every local cost agrees with that of $G^-$. Contracting all the
short edges in $G^+$ gives feasible flows on $G_{N,k}$, since
internal divergences cancel. Discarding their costs leaves the
lower bound of Lemma~\ref{lem:cert} valid for the uniform objective.

\lead{Equalizing the distances}
Use a binary basis of the field with $2^q$ elements to identify
its elements with length-$q$ leaf strings. Pick distinct elements
$x_i$. For each nonzero field element $\alpha$ use the assignment
$i\mapsto\alpha x_i$ in every copy of $T$ on both sides. The
common prefix length of two leaves depends only on the binary
string of $\alpha(x_i-x_j)$, which runs over all nonzero strings.
Thus the average of \eqref{eq:tree} is a constant $\bar D$ on
distinct pairs. Fewer than $2N$ assignments suffice.

Realize this average on each side by chaining the copies with
bridges. Divide each copy's lengths by the number of copies.
For bridge attachments subdivide edges at fresh degree-two
vertices, preserving their lengths. Give bridges any positive
length. For each label take the sum of its terminal-minus-root
divergences over the copies. All bridge flows vanish, since every
copy has zero net divergence for each label. Hence the objectives
add independently. All degrees are still at most three.

\begin{proof}[Completion of Theorem~\ref{thm:main}]
Apply Theorem~\ref{thm:real} with one common scale $\gamma$ to the
two graphs. Every group of at most $k$ labels is compatible on
both sides with common squared pair distance $\gamma\bar D$.
The minus family is globally compatible. For an equidistant
compatible family of $s$ labels, $P(p)=\gamma\bar D(1-\sum p_i^2)/2$
has its maximum at uniform weights. Consequently
\begin{align*}
 r_{+,k}^2=r_{-,k}^2&=\gamma\bar D(k-1)/(2k),\\
 r_-^2&=\gamma\bar D(N-1)/(2N),\\
 r_+^2&\ge\gamma(1-1/N)(2-k/N).
\end{align*}
The two records agree since every local cost equals the weighted
sum of the same pair distances. The scale cancels in both ratios. Let $\varepsilon\downarrow0$
at fixed $N,k$, so $\bar D\to2$. In fact the ratios of squares
converge to the claimed lower bounds by the quotient comparison
for these very graphs. Zero padding preserves all joint costs
and hence all radii by \eqref{eq:var}. The case $k=N$ is immediate.
Finally let $N\to\infty$ at fixed $k$ and use
Proposition~\ref{prop:strict}.
\end{proof}

\section{When the observed fraction stays positive}\label{sec:rate}

To prove Theorem~\ref{thm:prop}, sample a set of labels and use
a joint law chosen for that set. A label appears only part of the
time. Conditioning on its appearance can change the distribution
of a proposed center. We need one center distribution for all the
labels, while each input must keep its own prescribed law.

The proof has three steps. First, move mass between cells with a
bound on the change of a correlation integral. Second, separate
rare outcomes so that a typical cell reveals little about which
labels were sampled. Third, split large weights into copies of
the same label. It is the number of distinct original labels
sampled that must stay within the observation budget.

We work first with finite probability spaces. All logarithms are
natural. Constants in $O_{a_0}$ depend only on a fixed lower bound
$a_0>0$ for the sampling probability.

\Needspace{12\baselineskip}
\subsection{Redistributing mass among cells}

\begin{lemma}\label{lem:move}
Let $m_b\ge0$ and $w_b>0$ be masses on finitely many cells, with
the same total $C>0$. Associate a vector $g_b$ to each cell.
A row of point values $Y$ has cell masses $m_b$ and second moment
integral $P$ with respect to this mass. There is a reassignment
to cell masses $w_b$ preserving the law of the values, for which
the change in the integral of $\ip{Y}{g_b}$ has absolute value
at most
\[
  2(1+\sqrt{G/C})\sqrt{P\chi},\qquad
  G=\sum_b w_b|g_b|^2,\qquad
  \chi=\sum_b(1+|g_b|^2)\frac{(m_b-w_b)^2}{w_b}.
\]
\end{lemma}
\begin{proof}
Write $l_b=\min(m_b,w_b)$, $r_b=m_b-l_b$, $s_b=w_b-l_b$ and
$\tau=\sum r_b=\sum s_b$. Send mass from cell $b$ to $j$ according to
\begin{equation}\label{eq:move}
 \pi_{bj}=(1-\tau/C)l_b\ind_{\{b=j\}}+(r_bw_j+l_bs_j)/C.
\end{equation}
Its row and column sums are $m_b$ and $w_j$. Split each original
cell proportionally, independently of the point value within it.
Let $y_b$ be its old mean, set to zero in an empty cell, and
$\bar g=\sum w_b g_b/C$. The old integral minus the new one is
\[
 \sum_b r_b\ip{y_b}{g_b-\bar g}
 +\frac{\tau}{C}\sum_b l_b\ip{y_b}{g_b}
 -\frac1C\ip{\sum_b l_b y_b}{\sum_j s_j g_j}.
\]
Here $\sum m_b|y_b|^2\le P$. Since $r_b^2/m_b\le(m_b-w_b)^2/w_b$
(with $0/0=0$), the first term has magnitude at most
$(1+\sqrt{G/C})\sqrt{P\chi}$. For the other two terms use
$\tau^2\le C\chi$, $|\sum s_jg_j|^2\le C\chi$ and $l\le m,w$.
Cauchy--Schwarz gives respective bounds $\sqrt{G/C}\sqrt{P\chi}$
and $\sqrt{P\chi}$.
\end{proof}

\subsection{A common center for randomly included rows}

Let $p$ be a probability vector and $\delta=\max_i p_i$.
Let $q_i=\xi_i/a$, where the $\xi_i$ are independent Bernoulli
variables of parameter $a\in[a_0,1)$. One distinguished row may
instead have $q_i=1$. Vectors $Y_i\in\R^d$ can depend on all
the indicators and on additional randomness. Define
\[
 F=\sum_i p_iq_iY_i,\qquad
 P=\E\sum_i p_i q_i|Y_i|^2,\qquad H=\E|F|^2,\qquad
 \nu_i(E)=\E[q_i\ind_{\{Y_i\in E\}}].
\]
Each $\nu_i$ is a probability law. Here $P$ and $H$ denote second moments. In this section $P$
does not denote the pair cost $P(p)$ of Section~\ref{sec:upper}.

\begin{lemma}[Preserving the marginals]\label{lem:glue}
For $0<h<1/2$ and $\Delta=\delta d\log(e/h)$, there are jointly
defined vectors $Y'_i\sim\nu_i$ and $U$ such that
\begin{equation}\label{eq:glue}
 \E\sum_i p_i|Y'_i-U|^2\le
 P-aH+O_{a_0}\!\left(h+\frac{\Delta}{1-a}\right)P .
\end{equation}
\end{lemma}
\begin{proof}
If $P=0$ take $U=0$ and the given marginals. Otherwise rescale to
$P=1$. Since $\sum p_iq_i\le1/a$, we have $H\le1/a$ by
Cauchy--Schwarz. It suffices to prove the estimate for $h$ small
depending on $a_0$, using $U=0$ otherwise. We seek a saving
\[
             2\E\ip{U}{\sum_i p_iY'_i}-\E|U|^2
\]
of at least $aH$ up to the error in \eqref{eq:glue}.

\lead{Common cells and exceptional outcomes}
Cover $|F|\le1/h$ by balls of radius $\sqrt h$. A maximal separated
set and the disjoint balls of half that radius give a cover of size
at most $L=(1+2h^{-3/2})^d$. Assign each point to the first covering
ball. Put the outcomes outside the large ball and all cells of
probability below $h^2/L$ into one exceptional event $T$.
Its probability $t$ is at most $(1+1/a)h^2$. For each surviving
cell $b$ put $\rho_b=\Prob(b)$ and $g_b=\E[F\mid b]$. Then
\begin{equation}\label{eq:goodcells}
 G_0=\sum_b\rho_b|g_b|^2\le H,\qquad
 G_0\ge H-H_T-h,\qquad H_T=\E[\ind_T|F|^2].
\end{equation}
The conditional mean has no greater squared error than the ball
center. In particular we have made no assumption that $H_T$ is small.

\lead{Recovering the exceptional part}
Give the original outcomes in $T$ mass $1/a$ times their original
probability and set $U=aF$ there. For row $i$ keep $Y_i$ with
conditional probability $a q_i$. This contributes exactly the
part of $\nu_i$ from $T$, of mass $r_i=\E[q_i\ind_T]\le t/a$.
Fill the remaining mass $t/a-r_i$ from the nonexceptional part
of $\nu_i$, taking the same fraction
\[
             \theta_i=(t/a-r_i)/(1-r_i)=O_{a_0}(t)
\]
of that part in every surviving cell. This is possible as $t/a<1/2$.
Whenever a row needs filling, sample independently from its own
normalized nonexceptional law.
The weighted second moment of the fillers is $O_{a_0}(t)$.
On the enlarged event the squared-norm integral of $U$ is $aH_T$.
The inner-product integral from retained values is also $aH_T$,
because the retention probabilities multiply the weighted sum
by $a$ relative to $F$. The fillers change it by at most
$O_{a_0}(\sqrt t)$ by Cauchy--Schwarz. The saving here is therefore
at least $aH_T-O_{a_0}(h)$.

\lead{How much a surviving cell reveals}
For every such $b$ write $u_{ib}=\E[q_i\mid b]$. We claim
\begin{equation}\label{eq:info}
 \sum_i p_i(u_{ib}-1)^2
 \le \frac{\delta}{2a^2}\log(1/\rho_b)
 \le O_{a_0}(\delta d\log(e/h)).
\end{equation}
Ignore the constant row. The conditional law of the indicators
given $b$ has density at most $1/\rho_b$ relative to their product
law. Its relative entropy is thus at most $\log(1/\rho_b)$.
It dominates the sum of the relative entropies of its one-coordinate
marginals against the original Bernoulli laws. Indeed, subtracting
that sum leaves the relative entropy against the product of the
conditional marginals, which is nonnegative by Jensen's inequality.
Bernoulli relative entropy $D(x\Vert a)$ is at least $2(x-a)^2$,
since its second derivative in $x$ is $1/[x(1-x)]\ge4$ and the
value and derivative vanish at $a$. Endpoints follow by continuity. Use $x=a u_{ib}$ and $\rho_b\ge h^2/L$
to obtain \eqref{eq:info}.

\lead{Fitting the remaining rows to one center law}
After removing fillers the cell masses for row $i$ are
$m_{ib}=(1-\theta_i)\rho_b u_{ib}$. Give every row target masses
$w_b=c\rho_b$, where $c=(1-t/a)/(1-t)$. Both totals are
$C=1-t/a\ge1/2$. The important point is to retain
a factor $\sqrt{G_0}$ in the error. If $G_0>0$, use
Lemma~\ref{lem:move} with the rescaled vectors
$\widetilde g_b=g_b/\sqrt{G_0}$. Then
$\sum_b w_b|\widetilde g_b|^2=c\le1$. Since
$c=1+O_{a_0}(t)$ and $\theta_i=O_{a_0}(t)$, \eqref{eq:info} gives
\begin{align*}
 \sum_i p_i\chi_i
 &=\sum_b\frac{\rho_b(1+|\widetilde g_b|^2)}{c}
        \sum_i p_i\big((1-\theta_i)u_{ib}-c\big)^2\\
 &\le O_{a_0}(\Delta+t^2).
\end{align*}
Here $\chi_i$ refers to the rescaled vectors, and
$\sum_b\rho_b(1+|\widetilde g_b|^2)\le2$.
The remaining row moments $P_i$ satisfy $\sum_i p_iP_i\le1$.
Apply Cauchy--Schwarz to $\sum_i p_i\sqrt{P_i\chi_i}$ and undo the
rescaling. The total weighted change of inner products is at most
\[
                   O_{a_0}\big(\sqrt{G_0}(\sqrt\Delta+t)\big).
\]
For $G_0=0$ all surviving $g_b$ are zero and the same conclusion
holds with arbitrary reassignment.

Before filler removal the weighted inner-product integral against
$g_b$ was $G_0$ by conditional expectation. Removal changes it by
$O_{a_0}(t)$, using $\max_i\theta_i=O_{a_0}(t)$, $P=1$ and
$\sum_i p_i u_{ib}\le1/a$. Give cell $b$ mass $w_b$ on the remaining
part, put $U=g_b$ and sample the reassigned rows independently
conditional on the cell. This part contributes $cG_0\le G_0$ to
the squared-norm integral of $U$.

\lead{Using the surplus from the common cells}
Combining the two parts restores every marginal and gives a saving
at least $aH_T+G_0-C_1(h+\sqrt{G_0\Delta})$, where $C_1$ depends
only on $a_0$. By \eqref{eq:goodcells},
\[
 aH_T+G_0\ge aH-ah+(1-a)G_0,\qquad
 (1-a)G_0-C_1\sqrt{G_0\Delta}\ge-\frac{C_1^2\Delta}{4(1-a)}.
\]
Undoing the normalization proves \eqref{eq:glue}.
\end{proof}

\subsection{Sampling with a reference label}

\begin{proof}[Proof of Theorem~\ref{thm:prop}]
It suffices to treat finite laws. Indeed, replacing each input by
a finite approximation at $W_2$ distance at most $\epsilon$ changes
both radii by at most $\epsilon$ by the triangle inequality. This
reduction will only be used to prove the upper bound on $B$.

Use $r_k$ as the unit of length, so $r_k=1$ in the rescaled cube.
Write $x=d/N$ and $h=\sqrt{x\log(e/x)}$. We may assume $h$
small depending on $\lambda_0$, since $r\le2r_k$ by taking one
input as center. Put
\[
              a=k/N-2h,\qquad b=1-a,\qquad m=Nh/b.
\]
Then $a\ge\lambda_0/2$ and $b\ge2h$. We will use the parameter $a$
to sample copies independently and $b$ to control the number of
original labels represented.

\lead{Splitting large weights}
Choose $p$ maximizing $V$. Replace label $i$ by
$n_i=\max(1,\lceil m p_i\rceil)$ copies of its law, each of weight
$p_i/n_i$. The value at these weights is unchanged by the
center formula in Lemma~\ref{lem:var}. Let $M=\sum_i n_i$ and
continue to denote the new weights by $p$. We have
\begin{equation}\label{eq:split}
 M-N\le m,\qquad \delta=\max_i p_i\le 1/m,\qquad
 \frac{\delta d\log(e/h)}{b}
 \le\frac{x\log(e/x)}h=h ,
\end{equation}
where $x\le h$. In particular the error coefficient in
Lemma~\ref{lem:glue} is $O_{\lambda_0}(h)$ even for $k/N$ close to one.

Select each copy independently with probability $a$. Let $K(S)$
be the number of distinct original labels represented in the
selected set $S$. The $N$ indicators for these labels are independent
because their copy blocks are disjoint. The probability for block
$i$ is $1-b^{n_i}\le a+b(n_i-1)$. Therefore
\begin{equation}\label{eq:distinct}
 \E K\le Na+b(M-N)\le k-Nh,\qquad
 \Prob(K>k)\le e^{-2Nh^2}\le h .
\end{equation}
For the tail estimate, the centered log moment generating function
of a Bernoulli variable is at most $t^2/8$, since its second
derivative is a Bernoulli variance under an exponential tilt and
is at most $1/4$. Sum over the blocks and apply Markov's inequality
with $t=4h$. Finally $Nh^2=d\log(e/x)\ge\log(e/x)$.
These probabilities are for the independent selection before any
reference label is specified.

\lead{A law for each selected set}
For each nonempty subset $S$ of the $M$ copies choose one joint
law $(X_i^S)_{i\in S}$ minimizing the pair cost at the normalized
restriction of $p$. Use any law if $s_S=\sum_{i\in S}p_i=0$.
With zero understood for zero mass, put
\[
 v_S=s_S^{-2}\sum_{i<l,\ i,l\in S}
                 p_i p_l\E|X_i^S-X_l^S|^2
 \le 1+3\ind_{\{K(S)>k\}} .
\]
Indeed, if $K(S)\le k$, a center that works for these originals
works for every copy and costs at most one in squared distance.
Otherwise use $r\le2$. This argument needs no queries on copies.
The law for each $S$ is fixed before choosing a reference.

\lead{Conditioning on a reference copy}
Draw $j$ with probabilities $p_j$ and $X_j\sim\mu_j$.
Given $j,X_j$, include $j$ in $S$ and include each other copy
independently with probability $a$. Draw from the chosen law for
$S$ conditional on $X_j^S=X_j$. In this conditional experiment put
\[
 Y_i=X_i^S-X_j\ (i\in S),\qquad Y_i=0\ (i\notin S),\qquad
 q_j=1,\quad q_i=\ind_{\{i\in S\}}/a\ (i\ne j).
\]
Apply Lemma~\ref{lem:glue} conditionally on $j,X_j$ and average.
For each $i$, $X_j+Y'_i$ has law $\mu_i$. For fixed $j,S$
containing $i$, integrating over $X_j$ restores the original
marginal, and $q_i$ compensates for inclusion. The law of
$X_j+U$ is one common center after nearest-point projection onto
the cube, which can only decrease costs. Denote the averaged
moments of the lemma by $\bar P,\bar H$. Then
\begin{equation}\label{eq:agg}
 r^2=V(p)\le\bar P-a\bar H+O_{\lambda_0}(h)\bar P .
\end{equation}

Let $\E_S$ now use independent inclusion with probability $a$
on \emph{all} copies. The preceding joint probability of $(j,S)$
was $p_j\ind_{\{j\in S\}}\Prob(S)/a$. Thus
\begin{equation}\label{eq:mom}
       \bar P=2a^{-2}\E_S[s_S^2 v_S],\qquad
       \bar H=a^{-3}\E_S[s_S^3 v_S].
\end{equation}
The first sum counts every unordered pair twice. For the second,
use $Y_j=0$ and the identity
\[
 \sum_{j\in S}p_j\left|\sum_{i\in S}p_i(X_i^S-X_j^S)\right|^2
       =s_S\sum_{i<l,\ i,l\in S}p_i p_l|X_i^S-X_l^S|^2,
\]
which follows from \eqref{eq:anova}. Fixing the same joint law
for all references in $S$ is essential here.

Under independent selection, $\bar P\le 8/a^2$, $\E_S s_S=a$
and $\operatorname{Var}_S(s_S)\le\delta$. For $g(s)=s^2(2-s)$ on
$[0,1]$, $0\le g\le1$ and $g''\le4$. Taylor's inequality, together
with \eqref{eq:mom} and \eqref{eq:distinct}, gives
\[
 \bar P-a\bar H=a^{-2}\E_S[g(s_S)v_S]
 \le 2-a+a^{-2}\big(2\delta+3\Prob(K>k)\big)
 \le 2-k/N+O_{\lambda_0}(h).
\]
Here $\delta\le b/(Nh)\le h$ since $Nh^2\ge1$.
Use \eqref{eq:agg} and restore the units to obtain \eqref{eq:quant}.
The limits follow by sandwiching $A$ between $2-k/N$ and $B$.
\end{proof}

No bound on the number of atoms or on the ratio of a pointwise
displacement to its root mean square enters the estimate. The
power $1/2$ is an upper error rate from this argument. We do not
claim it is optimal.

\section{Estimation and the scope of the bounds}\label{sec:end}

\begin{corollary}[Multiplicative error]\label{cor:minimax}
For $d\ge3$ and fixed $k\ge2$, with the number of labels unrestricted,
the optimal worst-case factor for estimating $r>0$ from $\cO_k$ is
$2^{1/4}$ under loss $\max(\widehat r/r,r/\widehat r)$. If estimates
must always be upper bounds, the factor is $\sqrt2$. With $3\le d=o(N)$
and $k/N\to\lambda\in(0,1]$, the two optimal factors tend respectively
to $(2-\lambda)^{1/4}$ and $\sqrt{2-\lambda}$.
\end{corollary}
\begin{proof}
For fixed $k$, use $2^{1/4}\sqrt{P_*}$ and $\sqrt{2P_*}$, respectively,
by \eqref{eq:strict}. Even knowledge of pairwise distances suffices
for these guarantees. For a given nonzero record let $l,u$ be the
infimum and supremum of radii consistent with the record. They are positive and
finite by the pairwise bounds. The geometric mean $\sqrt{lu}$ and
the upper endpoint $u$ give the optimal factors $\sqrt{u/l}$ and
$u/l$, since the same estimate must serve radii arbitrarily close to
either endpoint. Taking suprema gives $A_{N,k,d}^{1/4}$ and
$A_{N,k,d}^{1/2}$ at fixed size. Apply Theorems~\ref{thm:main}
and~\ref{thm:prop}.
\end{proof}

For the proportional regime there is also a simple asymptotically
optimal two-sided estimate. Set $a_N=2-k/N$ and use
$\widehat r=a_N^{1/4}r_k$. Indeed, $\widehat r/r\le a_N^{1/4}$
and $r/\widehat r\le B_{N,k,d}^{1/2}/a_N^{1/4}$. Both bounds
tend to $(2-\lambda)^{1/4}$. This estimate needs only $r_k$.

\lead{Why the quotient theorem cannot replace the dimension argument}
For three planar labels already, $A_{3,2,2}=2$ and $B_{3,2,2}=8/3$.
To see this, draw a regular $3m$-gon inside the square, $m\ge2$,
with angular step $\theta=2\pi/(3m)$. Law $i$ is uniform on vertices
of index $i$ modulo three. Consecutive vertices have squared distance
$D$, the pair minimum by rotation. Every joint tuple uses three
distinct vertices, at least two of which are nonadjacent. Its sum of
squared pair distances is at least $2D+4D\cos^2(\theta/2)$.
Three consecutive vertices, rotated uniformly by multiples of three
steps, attain this. Uniform weights therefore give
\[
       r^2\ge \frac{D}{9}(2+4\cos^2(\theta/2)),\qquad r_2^2=D/4 .
\]
The latter follows from \eqref{eq:var}. Three Dirac masses forming
an equilateral triangle of squared side $D$ have the same pair record
and squared radius $D/3$. Let $m\to\infty$ and use the universal
upper bounds. In particular the quotient value $2-2/3$ is too small
for this comparison. Our construction for arbitrary $k$ uses three
ground coordinates. We make no matching planar claim for $k>2$.

\lead{Finite checks}
The source includes a stand-alone program using integer and rational
arithmetic. For Proposition~\ref{prop:square} it checks the routing
inequality on all $24^4$ ordered tuples and constructs the four joint
laws, testing their marginals and each triple. For $3\le N\le10$
and $2\le k<N$ it checks the incidence potentials, divergences and
costs on 36 graphs, and tests the reweighting in \eqref{eq:coeff}
on 108 variants with unequal lengths. Further checks cover
\eqref{eq:move} on three cells, including empty source cells,
and the identities \eqref{eq:mom} with nonuniform weights.
The program also enumerates weights with denominator six for
$3\le N\le7$ in the coefficient bounds of Theorem~\ref{thm:quot},
checks the distribution of $K$ by two methods in 180 sampling
examples, and tests the ordered matching in Corollary~\ref{cor:line}.
The proofs are independent of these checks.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\begingroup
\small
\setlength{\bibsep}{4pt}

\endgroup

\begin{thebibliography}{99}
\bibitem{ac}
M.~Agueh and G.~Carlier, Barycenters in the Wasserstein space,
\emph{SIAM J. Math. Anal.} \textbf{43} (2011), 904--924.
\doi{10.1137/100805741}.

\bibitem{ann}
A.~Andoni, A.~Naor and O.~Neiman, Snowflake universality of
Wasserstein spaces, \emph{Ann. Sci. \'Ec. Norm. Sup\'er.} (4)
\textbf{51} (2018), 657--700. \doi{10.24033/asens.2363}.

\bibitem{henk}
M.~Henk, A generalization of Jung's theorem,
\emph{Geom. Dedicata} \textbf{42} (1992), 235--240.
\doi{10.1007/BF00147552}.

\bibitem{kerber}
M.~Kerber and R.~Sharathkumar, Approximate \v{C}ech complexes in low
and high dimensions, \href{https://arxiv.org/abs/1307.3272}{arXiv:1307.3272}
(2013).

\bibitem{la}
C.~T. Li and V.~Anantharam, Pairwise multi-marginal optimal transport
and embedding for earth mover's distance,
\href{https://arxiv.org/abs/1908.01388}{arXiv:1908.01388} (2019).

\bibitem{pz}
V.~M. Panaretos and Y.~Zemel,
\emph{An Invitation to Statistics in Wasserstein Space},
Springer, Cham, 2020. \doi{10.1007/978-3-030-38438-8}.

\bibitem{pass}
B.~Pass, Generalized barycenters and variance maximization on metric
spaces, \emph{J. Fixed Point Theory Appl.} \textbf{25} (2023),
Paper No.~5. \doi{10.1007/s11784-022-01015-x}.
Theorem numbering follows
\href{https://arxiv.org/abs/2006.02984}{arXiv:2006.02984}.

\bibitem{sch}
I.~J. Schoenberg, Remarks to Maurice Fr\'echet's article
\textquotedblleft Sur la d\'efinition axiomatique d'une classe d'espaces distanci\'es
vectoriellement applicables sur l'espace de Hilbert\textquotedblright,
\emph{Ann. of Math.} (2) \textbf{36} (1935), 724--732.
\doi{10.2307/1968654}.

\bibitem{lindheim}
J.~von Lindheim, Simple approximative algorithms for free-support
Wasserstein barycenters, \emph{Comput. Optim. Appl.} \textbf{85}
(2023), 213--246. \doi{10.1007/s10589-023-00458-3}.

\bibitem{wang}
Y.~Wang, Y.~Li, Q.~Yang and H.~Ding,
\href{https://proceedings.mlr.press/v267/wang25be.html}{Finding
Wasserstein ball center: efficient algorithm and the applications
in fairness}, in \emph{Proceedings of the 42nd International
Conference on Machine Learning}, Proc. Mach. Learn. Res.
\textbf{267} (2025), 63490--63515.
\end{thebibliography}
\end{document}